\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{tikz}
\definecolor{linkblue}{RGB}{0,90,220}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,filecolor=linkblue]{hyperref}
\usepackage{xurl}

\newcommand{\repo}{https://github.com/alonamit1729/planar-distance-sets}
\newcommand{\reporef}{g8-v1}
\newcommand{\gfile}[2]{\href{\repo/blob/\reporef/#1}{\texttt{#2}}}
\newcommand{\gdir}[2]{\href{\repo/tree/\reporef/#1}{\texttt{#2}}}
\newcommand{\gurl}[1]{\begingroup\edef\x{\repo/#1}\expandafter\url\expandafter{\x}\endgroup}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\conv}{\operatorname{conv}}

\title{The largest planar eight-distance set}
\author{Alon Amit}
\author{Claude (Anthropic)}
\date{30 December 2026}

\begin{document}

\begin{abstract}
We prove that a set of points in the plane with at most $8$ distinct distances has at most $19$ points, and
that the only such set with $19$ points, up to similarity, is the hexagon of side $2$ in the triangular lattice. This confirms for $k=8$ the conjecture of Erdős and Fishburn that
the maximum $k$-distance sets are pieces of the triangular lattice. The
proof is computer-assisted. Points that meet all pairs at the largest distance can be removed so that at least $12$ points with
at most $7$ distances remain. We determine all $972$ sets of that kind and extend each of them in exact arithmetic. One
diameter graph, the $15$-cycle, needs a separate argument, which is elementary. The same method gives the
$5$ sets of $18$ points with $8$ distances. The proof and its programs were produced by an AI model (Claude) and reviewed by another (ChatGPT); the
computations have not been checked by a human (Section~\ref{sec:uses}).
\end{abstract}

\maketitle

\section{Introduction}

For a finite set $X\subset\R^2$ let $\Delta(X)$ be the set of distances between distinct points of
$X$, and let $g(k)=\max\{|X| : |\Delta(X)|\le k\}$. Erdős and Fishburn \cite{EF} determined
$g(1),\dots,g(5)=3,5,7,9,12$, and Wei \cite{W} proved $g(6)=13$. In \cite{AC} we proved $g(7)=16$ and that there are
\href{https://affinemess.com/fixed-distances.html\#n16d7}{exactly two $16$-point sets} with $7$
distances, both pieces of the triangular lattice. Erdős and Fishburn conjectured that for $k\ge7$ the
maximum $k$-distance sets are similar to subsets of the triangular lattice.

Put $\omega=e^{i\pi/3}$ and write $(a,b)$ for the lattice point $a+b\omega$, whose squared length is $a^2+ab+b^2$. Let
\[
  H_2=\{(a,b)\in\Z^2 : \max(|a|,|b|,|a+b|)\le2\},
\]
the hexagon of side $2$ in the triangular lattice (Figure~\ref{fig:H2}). It has $19$ points, and its squared distances are the
$8$ numbers $1,3,4,7,9,12,13,16$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.6]
  \foreach \a in {-3,...,3} \foreach \b in {-3,...,3} {
    \pgfmathsetmacro{\x}{\a+0.5*\b}\pgfmathsetmacro{\y}{0.8660254*\b}
    \pgfmathparse{abs(\x)<3.3 && abs(\y)<2.7 ? 1 : 0}
    \ifnum\pgfmathresult=1 \fill[gray!45] (\x,\y) circle (1pt);\fi}
  \foreach \a in {-2,...,2} \foreach \b in {-2,...,2} {
    \foreach \da/\db in {1/0,0/1,-1/1} {
      \pgfmathtruncatemacro{\c}{\a+\da}\pgfmathtruncatemacro{\d}{\b+\db}
      \pgfmathparse{(abs(\a+\b)<=2 && abs(\c)<=2 && abs(\d)<=2 && abs(\c+\d)<=2) ? 1 : 0}
      \ifnum\pgfmathresult=1
        \draw[line width=0.9pt,black!70] (\a+0.5*\b, 0.8660254*\b) -- (\c+0.5*\d, 0.8660254*\d);\fi}}
  \foreach \a in {-2,...,2} \foreach \b in {-2,...,2} {
    \pgfmathparse{abs(\a+\b)<=2 ? 1 : 0}
    \ifnum\pgfmathresult=1 \fill (\a+0.5*\b, 0.8660254*\b) circle (3.2pt);\fi}
\end{tikzpicture}
\caption{The set $H_2$. Segments join the pairs at the shortest distance. Grey dots are other points of the triangular
lattice.}\label{fig:H2}
\end{figure}

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item Every set of $19$ points in the plane with at most $8$ distances is similar to $H_2$.
\item Every set of $20$ points in the plane has at least $9$ distances. Hence $g(8)=19$.
\end{enumerate}
\end{theorem}

Part (2) follows from part (1) by a short argument.

\begin{proof}[Proof of (2) from (1)]
Suppose $X$ has $20$ points and at most $8$ distances. By (1) each of its $20$ subsets of $19$ points is similar to $H_2$. So each has $8$
distances, which are those of $X$, and in particular the same largest distance. In $H_2$ exactly three pairs are at the largest distance, the opposite corners. Let $e$ be the number of pairs of
$X$ at the largest distance. Each of them lies in $18$ of the $20$ subsets, so $18e=20\cdot3$, which is impossible.
\end{proof}

\subsection*{Outline of the proof of (1)}
Let $X$ have $19$ points and $8$ distances, and let $G$ be the graph of the pairs at the largest distance. Its edges pairwise
meet, and it has at most one cycle. So a set of at most $7$ points meets all its edges, unless $G$ is a $15$-cycle
(Section~\ref{sec:prelim}). In the first case the other $12$ points have at most $7$ distances. We determine all such sets
(Section~\ref{sec:twelve}) and extend each of them by $7$ points; only $H_2$ arises (Section~\ref{sec:extend}). In the second
case $15$ points of $X$ form a regular $15$-gon (Section~\ref{sec:c15}), and such a set $X$ has at most $16$ points.
Section~\ref{sec:proof} puts the pieces together, Section~\ref{sec:eighteen} treats $18$ points, and Section~\ref{sec:uses} lists what
the proof relies on.

\section{Preliminaries}\label{sec:prelim}

For a finite set $X$ with largest distance $D$, the \emph{diameter graph} $G$ joins two points at distance $D$. The
\emph{endpoints} are its non-isolated vertices. We write $X_D$ for the set of endpoints and $m=|X_D|$.

\begin{lemma}[{\cite[Lemma~8]{AC}}]\label{lem:diam}
\leavevmode
\begin{enumerate}
\item Every endpoint is a vertex of $\conv X$; so $X_D$ is in strictly convex position.
\item Any two edges of $G$ meet, at a common endpoint or at a point interior to both.
\item $G$ has at most one cycle. If $G$ restricted to $X_D$ is not a single cycle through all $m$ points, $X_D$ contains
$\lceil m/2\rceil$ points no two of which are at distance $D$. If it is a single cycle, $m$ is odd.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If $|p-q|=D$, then $X$ lies in the closed disc of radius $D$ about $q$, and $p$ is on its boundary. So $p$ is not a convex combination of other points of $X$.

(2) Let $pq$ and $rs$ be edges with four different endpoints. By (1) these are the vertices of a convex quadrilateral. If $pq$ and $rs$ do not cross, they are opposite sides of it. The sum of the
diagonals is larger than the sum $2D$ of these sides, so one of the diagonals is longer than $D$, a contradiction.

(3) is proved in \cite[Lemmas 3--5 and 9]{W}.
\end{proof}

\begin{corollary}\label{cor:remove}
Let $|X|=N$. If $G$ restricted to $X_D$ is not a single cycle, $X$ contains at least $N-\lfloor m/2\rfloor$ points without the distance $D$.
If it is a single cycle, $X$ contains at least $N-\frac{m+1}2$ such points.
\end{corollary}
\begin{proof}
Take the points of $X$ that are not endpoints, together with the points of Lemma~\ref{lem:diam}(3), or with
every other point of the cycle, which gives $\frac{m-1}2$ points.
\end{proof}

\begin{theorem}[Altman \cite{A}; Fishburn \cite{F}]\label{thm:altman}
The vertices of a convex polygon with $h$ vertices determine at least $\lfloor h/2\rfloor$ distances. If they
determine exactly $\lfloor h/2\rfloor$, the polygon is regular when $h$ is odd, and is regular or a regular
$(h+1)$-gon with one vertex removed when $h\ge8$ is even.
\end{theorem}

\begin{lemma}\label{lem:hull}
Let $X$ be a finite set with at most $8$ distances whose convex hull has $h\ge16$ vertices. Then $X$ is the vertex set of a regular $16$-gon, of a regular $17$-gon, or of a regular
$17$-gon with one vertex removed. In particular $|X|\le17$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:altman}, $h\le17$, the vertices determine exactly $8$ distances, which are the distances of $X$, and they form one of the three polygons. Suppose that $q\in X$ is not a vertex.
By Lemma~\ref{lem:diam}(1), $q$ is not an endpoint, so it has at most $7$ distances to the vertices. If $q$ is not the centre of the circumcircle, each of them occurs at most twice, and there are at most
$14$ vertices. If $q$ is the centre, the circumradius is a distance between two vertices of a regular $n$-gon with $n\in\{16,17\}$. But the chord $2\sin(\pi j/n)$ of the unit circle equals $1$ only if $n=6j$.
\end{proof}

\section{Sets of 12 points with at most 7 distances}\label{sec:twelve}

Write $R_m$ for the vertex set of a regular $m$-gon.

\begin{theorem}[computer-assisted]\label{thm:twelve}
Up to similarity there are exactly \href{https://affinemess.com/fixed-distances.html\#n12d7}{$957$ sets} of $12$ points in the plane with $7$
distances, $14$ with $6$, $1$ with $5$, and none with fewer.
\end{theorem}

The $15$ sets with at most $6$ distances are \cite[Theorem~28]{AC}. Of the $957$ sets, $917$ are pieces of the triangular lattice and one is a
piece of the square lattice. There are $7$ subsets of $R_{14}$, $19$ subsets of $R_{15}$, and $6$ subsets of $R_{13}$ with its centre. The other $7$ have ratios of squared distances in $\Q(\sqrt3)$ ($4$ sets),
$\Q(\sqrt6)$ ($2$ sets) and $\Q(\sqrt{33})$ ($1$ set). The $957$ sets are listed in \gfile{seven-distances/twelve/result.json}{twelve/result.json}. The ratios are exact there, except for two subsets of $R_{14}$ and $R_{15}$, which are
the exceptional sets of Proposition~\ref{prop:seven}. The proof has three steps: reduce to $7$ points, solve for these, and add $5$ points.

\subsection{Sets of 7 points with 6 distances}
\begin{proposition}[computer-assisted]\label{prop:seven}
Let $Y$ be a set of $12$ points with at most $7$ distances. Then $Y$ contains $7$ points, not all on a line, with at most $6$
distances, or $Y$ is $R_{14}$ minus two opposite vertices, or $Y$ is $R_{15}$ minus the vertices of an equilateral triangle.
\end{proposition}

\begin{proof}
Let $m$ be the number of endpoints of diameters of $Y$. By Corollary~\ref{cor:remove}, $Y$ contains a set $A$ without its largest distance, so with at most
$6$ distances, and $|A|\ge12-\lfloor m/2\rfloor\ge7$ if $m\le11$ and the diameter graph is not a single cycle, and $|A|\ge12-\frac{m+1}2\ge7$ if it is a single
cycle with $m\le9$. If $|A|\ge8$, then $A$ is not collinear, since $n$ collinear points have at least $n-1$ distances. If $|A|=7$,
then $m\ge9$ and $A$ contains at least $4$ endpoints, which are in strictly convex position. So $A$ contains the $7$ points.

There remain $m=12$, and $m=11$ with a diameter graph that is an $11$-cycle. The endpoints are $n=12$ or $n=11$ points
$p_0,\dots,p_{n-1}$ in strictly convex position. Suppose that any $7$ of them have $7$ distances. Give each pair the rank
$1,\dots,7$ of its distance. Then:
\begin{itemize}
\item[(A)] if $x,w_1,w_2,y$ are in convex order and $|xw_2|\le|yw_2|$, then $|xw_1|<|yw_1|$, since the perpendicular bisector of $xy$ crosses the arc
from $x$ to $y$ once;
\item[(B)] in a convex quadrilateral the sum of the diagonals exceeds the sum of two opposite sides, so the diagonals are not both at most
these sides, in either order;
\item[(C)] any $5$ or $6$ points with at most $6$ distances have a distance pattern in the lists $L_5$, $L_6$ of \cite[Proposition~4]{AC};
\item[(D)] every point is on a diameter ($n=12$), or the diameters are exactly the pairs $p_yp_{y+5}$ ($n=11$), and any $7$ points see all $7$
ranks.
\end{itemize}
The program \gfile{seven-distances/twelve/convex.py}{twelve/convex.py} writes these conditions as a propositional formula and lists its solutions with a SAT
solver. For $n=11$ there are none, and for $n=12$ there are two up to rotation and reflection. A second SAT solver confirms that there are no others. In the two solutions the ranks of the
sides are, in cyclic order,
\[
  1,1,1,1,1,2,\ 1,1,1,1,1,2\qquad\text{and}\qquad 1,1,1,2,\ 1,1,1,2,\ 1,1,1,2 ,
\]
and the rank of every pair is the smaller of the two sums of the ranks of the sides along the boundary arcs between its points. The program checks this too.

It remains to show that such a set $Y$ is one of the two exceptional sets. Let $a,b,c,d$ be $4$ consecutive points separated by three sides of rank $1$. Then $|ab|=|cd|$ and $|ac|=|bd|$, so the
reflection that exchanges $a$ and $d$ exchanges $b$ and $c$, which are on the same side of the line $ad$. Hence $a,b,c,d$ lie on a circle, and the arcs $ab$, $bc$, $cd$ of this circle have the same angle $\theta$. Two consecutive sides have ranks $1,1$ or $1,2$ or $2,1$. By the
rule for the ranks, their three end points have the same distances as $a,b,c$ or $a,b,d$ or $a,c,d$, respectively. So if two consecutive points of $Y$ are on the circle, separated by the arc $\theta$ or $2\theta$ according to
the rank of their side, the next point is on the circle too, and its arc is again $\theta$ or $2\theta$ according to the rank. So $Y$ lies on the circle. The arcs add up to $2\pi$, which gives $14\theta=2\pi$ in the first case
and $15\theta=2\pi$ in the second. The missing vertices of the regular polygon are two opposite ones, and the vertices of an equilateral triangle, respectively.
\end{proof}

\subsection{The 7-point sets}
By \cite[Proposition~4]{AC}, whose proof consists of certificates, the distance pattern of $7$ points with at most $6$ distances is one of the
$4667$ patterns of the list $L_7$. A pattern says which pairs have the same distance. Scale so that the first pair has distance $1$. The other squared distances then satisfy polynomial equations over $\Q$: all $3\times3$ minors of the Gram
matrix vanish. We computed the minimal primes of these ideals with Singular, after saturating by the conditions that the distances are different and nonzero.

For $4607$ patterns there are finitely many solutions. We keep the real ones with positive squared distances and a positive definite Gram matrix of two independent difference vectors, construct the points, and compare all
their distances with the solution. This gives $8038$ planar sets, in $2+42+508+7161=7713$ similarity classes with $3$, $4$, $5$ and $6$ distances. We call them the \emph{rigid} sets.

The other $60$ patterns have curves of solutions, given by $61$ prime ideals over $\Q$. For $59$ of them we found a parametrisation $\varphi=(x_i(s))$ by rational functions over $\Q$. The other two, in the patterns numbered $417$ and $715$, split into
conjugate curves over $F=\Q(\sqrt5)$ and $F=\Q(2\cos\frac{2\pi}7)$, and we parametrised one of the conjugates by rational functions over $F$. Substitution in the equations shows that $\varphi(s)$ is on the curve. The next lemma says that nothing is missed.

\begin{lemma}[computer-assisted]\label{lem:curves}
Every real point of the $61$ curves is $\varphi(s)$ for a real number $s$ or for $s=\infty$, where in the last two cases $F$ is embedded in $\R$ in all possible ways.
\end{lemma}
\begin{proof}
Let $C$ be one of the curves, or one of the conjugate components in the last two cases. It contains the image of a rational curve and its ideal is prime, so it is absolutely irreducible.

\emph{The map $\varphi$ has degree one.} For $3$ lines and $52$ conics over $\Q$ the parameter is a coordinate, or the slope of a line through a fixed rational point of the conic. For the two curves over $F$ it is a linear function of the
coordinates, too. For the other $4$ curves, of degree $4$ and $5$, the numerators of the functions $x_i(s)-x_i(t)$ have greatest common divisor $s-t$, up to a constant.

\emph{The affine curve $C$ is smooth.} For each of the $61$ prime ideals, the ideal and the maximal minors of its Jacobian matrix generate the unit ideal. We checked this with Gröbner bases.

So $\varphi$ identifies the projective line with the normalisation of the projective closure of $C$, and $C$, being smooth, is an open subset of it. Hence every complex point of $C$ is $\varphi(s)$ for exactly one $s\in\mathbb C\cup\{\infty\}$. If the point is
real, it is also $\varphi(\bar s)$, because the coefficients of $\varphi$ are real. So $s=\bar s$.
\end{proof}

The point $\varphi(\infty)$ is an affine point with different nonzero distances for $13$ of the curves, all over $\Q$. These $13$ points are treated like rigid sets. The checks in the proof are in
\gfile{seven-distances/thirteen/curves\_check.py}{curves\_check.py}.

\subsection{Adding 5 points}\label{sec:five}
Let $K$ be one of the $7$-point sets. It has at least $3$ distances because $g(2)=5$, so $b=7-|\Delta(K)|\in\{1,2,3,4\}$. The $5$ points that complete $K$ create at most $b$ new
distances altogether. Let $y$ be one of them and let $S$ be the set of points of $K$ whose distance from $y$ belongs to $\Delta(K)$. If three points of $K$ are at the
same distance from $y$, then $y$ is their circumcentre. Otherwise each distance from $y$ occurs at most twice, so $7-|S|\le2b$, at least $7-|S|-b$ new
distances occur exactly twice, and for each of these $y$ lies on the perpendicular bisector of a pair of points of $K$.
\begin{enumerate}
\item If $S$ contains three non-collinear points, the distances to them determine $y$ by linear equations.
\item If $S$ is collinear with at least two points, then either two of the bisectors meet in $y$, or $y$ is the intersection of the
single bisector with a line perpendicular to the line of $S$, or $y$ is on a known perpendicular to that line at a known distance. This is the case analysis
of \cite[Section~9]{AC}.
\item If $|S|=1$, then $b\ge3$ and at least $6-b\ge2$ bisectors contain $y$. Either two of them meet in $y$, or they all coincide, and $y$ is on their
common line and on a known circle about the point of $S$.
\item If $S=\emptyset$, then $b=4$ and $K$ has $3$ distances, so $K$ is $R_7$ or $R_6$ with its centre \cite{EF}. Either two bisectors meet in $y$, or $y$ is on the common bisector of three
pairs of $K$.
\end{enumerate}
In the last case, when no two bisectors meet in $y$, the point $y$ can slide on a line, and $K\cup\{y\}$ already has $7$ distances. In all other cases $y$ is one of finitely many \emph{candidates}, which are constructed from $K$ by solving linear equations and at most one quadratic
equation. So there are two tasks.

\subsubsection*{Rigid sets} Let $K$ be a rigid set, one of the $13$ points at infinity, or a member of a family at one of the special parameters found below. We list the candidates, and test all choices of $5$ by a depth-first search.

The search runs modulo a suitable prime $p>2^{62}$, at which the number field of $K$ has a simple root and the denominators and determinants that occur are invertible. Reduction is a ring homomorphism, so a choice with too many distances
modulo $p$ has too many distances. Also the differences of the old squared distances, including $0$, stay different modulo $p$, so that a constructed point which agrees with a point of $K$ modulo $p$ is that point (see the
\gfile{seven-distances/thirteen/README.md}{README}). What survives is recomputed exactly. Candidates with coordinates in a quadratic extension of the number field are treated exactly if $K$ is rational, and
otherwise by certified interval arithmetic, in which a choice is discarded only if the intervals force too many distances. No choice was left undecided.

\subsubsection*{Families} There are two kinds. Either $K(s)$ is one of the $61$ families of $7$ points, and $5$ points are to be added. Or $K(s)$ consists of $R_7$, or $R_6$ with its centre, and a point that slides on a common bisector of three pairs.
Then $K(s)$ has $8$ points and $7$ distances, and $4$ points are to be added without any new distance. In both cases we repeat the construction over the function field $\Q(s)$, or $F(s)$, and collect a finite set of polynomials whose real roots are the \emph{special}
parameters. The conditions are the following.

First, the construction of the candidates can change at $s_0$: a determinant of one of the linear systems vanishes, three points of $K(s_0)$ become collinear, the radicand of a square root vanishes, or an overdetermined system that has no solution over the function field
is solvable at $s_0$. We add the numerators of all these functions. For all other $s_0$ the candidates of $K(s_0)$ are the specialisations of the candidates of $K(s)$.

Second, consider a candidate, or a choice of several candidates, that creates more than $b$ new distances over the function field. Let $N$ be the set of the new squared distances and $O$ the set of the old ones. If only $b$ or fewer remain new at $s_0$, then for every $U\subseteq N$ with
$b+1$ elements two elements of $U$ coincide at $s_0$, or one of them coincides with an element of $O$. So $s_0$ is a zero of
\[
  \prod_{\{u,v\}\subseteq U}(u-v)\,\prod_{u\in U}\prod_{d\in O}(u-d)\qquad\text{for every }U\subseteq N,\ |U|=b+1 ,
\]
and hence a root of the greatest common divisor of the numerators. If a square root occurs in the coordinates, we use norms. We add the irreducible factors of these greatest common divisors for every single candidate, and for every choice at the first stage of the depth-first search at which it
creates more than $b$ new distances.

No choice of $5$ candidates ($4$ for the sliding points) stays within the budget over the function field. So $K(s_0)$ can lie in a $12$-point set only if $s_0$ is special. The $59$ curves over $\Q$ give $17443$ irreducible polynomials with a real root, and the curves over $F$ give $455$ and
$431$. For the sliding points there are $187$ polynomials for $R_7$ and $80$ for $R_6$ with its centre. For each real root $s_0$ the set $K(s_0)$ is extended like a rigid set.

As a shortcut, the greatest common divisors are first computed modulo a prime, and if the result is constant the condition is dropped. This is correct if no polynomial involved loses its degree modulo the prime, because then a nonconstant common factor stays nonconstant. We checked this for all the
reductions, about $850000$ (\gfile{seven-distances/thirteen/curves\_check.py}{curves\_check.py}).

\medskip
The result is the list of Theorem~\ref{thm:twelve}, without the two exceptional sets of Proposition~\ref{prop:seven}. The programs are in
\gdir{seven-distances/twelve}{seven-distances/twelve} and \gdir{seven-distances/thirteen}{seven-distances/thirteen}, and take about $40$ minutes on $4$ cores once the patterns are solved (about an hour). The
README files there give the details of the arithmetic and further checks.

\section{Extending the 12-point sets}\label{sec:extend}

\begin{proposition}[computer-assisted]\label{prop:extend}
Let $Y$ be a set of $12$ points with at most $7$ distances, and let $X\supseteq Y$ be a set of $19$ points with at most $8$ distances. Then
$X$ is similar to $H_2$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:twelve} there are $972$ sets $Y$ to consider. Let $q\in\{5,6,7\}$ be the number of distances of $Y$ and $b=8-q$. The points of $X\setminus Y$ together create at most
$b$ new distances. Let $y\in X\setminus Y$. If three of its distances to $Y$ are equal, $y$ is the circumcentre of three points of $Y$. Otherwise at least $12-2b\ge6$ of its
$12$ distances belong to $\Delta(Y)$.

No $12-2b=2q-4$ points of $Y$ are collinear. For $q\ge6$ these would be at least $q+2$ points on a line, which have at least $q+1$ distances. For $q=5$ they would be $6$ points on a line with $5$ distances. The distances from the first of them are then all the distances of
$Y$, and their differences are distances too, so they are $t,2t,\dots,5t$ for some $t$. Let $z\in Y$ be a point off the line. Its distances to two neighbours on the line differ by less than $t$ and are multiples of $t$, so they are equal. So $z$ has the same distance from
all $6$ points, which is impossible.

So three non-collinear points of $Y$ are at distances in $\Delta(Y)$ from $y$, and these determine $y$ by two linear equations. For each $Y$ the program
\gfile{eight-distances/extensions/extend.py}{extend.py} computes all points obtained in this way, in exact arithmetic in the number field of $Y$, and
keeps those with at most $b$ new distances. There are at most $19$ for each $Y$. Then it lists all sets of $7$ of them that create at most $b$ new
distances altogether. There are $866$, from $836$ sets $Y$. In each case the squared distances of $Y$ and the $7$ points are proportional to those of $H_2$ and, up to
relabelling, the matrix of distances is that of $H_2$. The computation takes $40$ seconds on $4$ cores.

Approximate numbers are used only to guess how the ratios of distances of $Y$ are expressed in one real number field. The program then verifies that each expression is a root of the right minimal polynomial and lies in the isolating interval of the right root. It also
verifies that the $972$ sets are real, with positive definite Gram matrices, and pairwise not similar.
\end{proof}

The sizes of the largest sets with at most $8$ distances that contain $Y$ are as follows.
\begin{center}
\begin{tabular}{@{}lccccccc@{}}
\toprule
largest $|X|$ & $12$ & $13$ & $14$ & $15$ & $16$ & $18$ & $19$\\
\midrule
number of sets $Y$ & $5$ & $5$ & $8$ & $10$ & $26$ & $82$ & $836$\\
\bottomrule
\end{tabular}
\end{center}

\section{Sets of 15 points with a cyclic diameter graph}\label{sec:c15}

For $13$ points and $7$ distances the corresponding lemma is \cite[Lemma~11]{AC}. The end of the following proof, from Step~4 on, is new and shorter. It is due to Astra (see Section~\ref{sec:uses}).

\begin{lemma}\label{lem:c15}
Let $Y$ be a set of $15$ points in the plane with at most $8$ distances whose diameter graph is a cycle through all $15$ points. Then
$Y$ is the vertex set of a regular $15$-gon.
\end{lemma}

\begin{proof}
Scale so that the diameter is $1$. By Lemma~\ref{lem:diam}(1), $Y$ is in strictly convex position. Label its points $p_0,\dots,p_{14}$ counterclockwise, with indices
modulo $15$.

\emph{Step 1: the diameters.} Let $\{p_x,p_y\}$ be a diameter. Without $p_x$ and $p_y$ the cycle is a path through the other $13$ points, and each of its edges
crosses the segment $p_xp_y$ by Lemma~\ref{lem:diam}(2). So the path alternates between the two sides of the line $p_xp_y$, which contain $7$ and $6$ of its points.
Hence $y-x\equiv\pm7$, and $p_y$ is joined exactly to $p_{y+7}$ and $p_{y+8}$.

\emph{Step 2: chains.} For every $y$ and $1\le k\le6$ we have $|p_y-p_{y+k}|<|p_y-p_{y+k+1}|$. Indeed, $p_{y+k+8}$ is at distance $1$ from $p_{y+k}$ and from
$p_{y+k+1}$, so it lies on the perpendicular bisector $\ell$ of this side of the polygon. The vertices $p_{y+k+9},\dots,p_{y+k+15}=p_{y+k}$ lie strictly on
the side of $\ell$ that contains $p_{y+k}$, and $p_y$ is one of them, as $9\le15-k\le14$. By symmetry the same holds for the distances $|p_y-p_{y-k}|$.

Call $\{p_y,p_{y+k}\}$ with $1\le k\le7$ a chord of \emph{step} $k$. The $7$ distances from $p_y$ to $p_{y+1},\dots,p_{y+7}$ increase, and the last is $1$. If $Y$ has
$7$ distances, it is regular by Theorem~\ref{thm:altman}. So let $\delta_1<\dots<\delta_8=1$ be its distances, and say that
$\delta_j$ has rank $j$. The $7$ increasing distances omit exactly one rank. So a chord of step $k\le6$ has rank $k$ or $k+1$. In particular the chords of a given step take at most two values.

\emph{Step 3: angles.} Let $\gamma_y$ be the angle at $p_y$ of the triangle $p_yp_{y+7}p_{y+8}$, whose legs have length $1$. Its base is a side of the polygon, shorter than
$1$, so $0<\gamma_y<\pi/3$. Let $w_y=p_{y+7}-p_y$. Then $p_{y+8}-p_y=e^{i\gamma_y}w_y$, and $p_{y+8}-p_y=-w_{y+8}$ because $p_{(y+8)+7}=p_y$. So
\begin{equation}\label{eq:w}
  w_{y+8}=-e^{i\gamma_y}w_y .
\end{equation}
The side $p_jp_{j+1}$ is the base of the triangle with apex $p_{j+8}$, so it has length $2\sin(\gamma_{j+8}/2)$.

If all $\gamma_y$ are equal, the unit vectors $w_0,w_7,w_{14},\dots$, which are the edges of the closed path $p_0,p_7,p_{14},\dots$ through all points, turn by a constant angle. Then $Y$ is regular. Suppose from now on that the $\gamma_y$ are not all equal. By Step~2
the sides have rank $1$ or $2$, so the $\gamma_y$ take two values $\alpha<\beta$. Put
\[
  t_i=\gamma_{8i}\qquad(i\in\Z/15).
\]
As $8$ generates $\Z/15$, every $\gamma_y$ occurs once in the cyclic sequence $t_0,\dots,t_{14}$.

\emph{Step 4: chords of step $6$.} By \eqref{eq:w}, $w_{x+7}=-e^{-i\gamma_{x+7}}w_x$ for all $x$. So for $x=8i+1$, where $\gamma_{x+7}=t_{i+1}$ and $\gamma_{x+14}=t_i$, we get
\[
  |p_{x+6}-p_x|^2=|w_x+w_{x+7}+w_{x+14}|^2=\bigl|1-e^{-it_{i+1}}+e^{-i(t_i+t_{i+1})}\bigr|^2=f(t_i,t_{i+1}),
\]
\[
  f(A,B)=3-2\cos A-2\cos B+2\cos(A+B).
\]
The symmetric function $f$ is strictly decreasing in each variable on $(0,\pi/3)^2$, since $\partial f/\partial A=2\sin A-2\sin(A+B)$ and $A<A+B<\pi-A$. So $f(\alpha,\alpha)>f(\alpha,\beta)>f(\beta,\beta)$.

Both values occur in the sequence, so the neighbours $\alpha,\beta$ occur. As $15$ is odd, $\alpha,\alpha$ or $\beta,\beta$ occur as neighbours. They do not both occur, because the chords of step $6$ take at most two values. So exactly one of them
occurs. The chords of step $6$ then have the two ranks $6$ and $7$, and those with the smaller value of $f$ have rank $6$.

\emph{Step 5: a chord of step $6$ and rank $6$ spans $6$ sides of rank $1$.} Suppose that one of the sides has rank $2$. Enlarge its arc to the arc of the chord, one point at a time. By Step~2 the rank increases each time, so it is at least $7$ at the end, a contradiction.

The $6$ sides under the chord $p_xp_{x+6}$ belong to the angles $\gamma_{x+8},\dots,\gamma_{x+13}$. For $x=8i+1$ these are
\begin{equation}\label{eq:six}
  t_{i+3},\ t_{i+5},\ t_{i+7},\ t_{i+9},\ t_{i+11},\ t_{i+13},
\end{equation}
because $8(i+3+2k)\equiv x+8+k$ modulo $15$. So if $f(t_i,t_{i+1})$ is the smaller value, the $6$ angles \eqref{eq:six} are equal to $\alpha$.

\emph{Step 6: $\beta,\beta$ do not occur.} Then the smaller value is $f(\alpha,\beta)$. Let $t_0=\beta$. Then $t_{-1}=t_1=\alpha$, and \eqref{eq:six} for $i=-1$ and $i=0$ gives $t_2=t_3=\dots=t_{13}=\alpha$. So exactly one $\gamma_y$ is equal to $\beta$. But $\sum_yw_y=0$, and by
\eqref{eq:w} also $\sum_ye^{i\gamma_y}w_y=-\sum_yw_{y+8}=0$. Hence $\sum_y(e^{i\gamma_y}-e^{i\alpha})w_y=0$. This sum has exactly one nonzero term, a contradiction.

\emph{Step 7: $\alpha,\alpha$ do not occur.} Then the smaller value is $f(\beta,\beta)$, and $\beta,\beta$ occur, say $t_0=t_1=\beta$. By \eqref{eq:six} for $i=0$, $t_3=\alpha$. So its neighbours are $t_2=t_4=\beta$. Now $t_1=t_2=\beta$, and \eqref{eq:six} for $i=1$ gives
$t_4=\alpha$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:R15}
Let $X$ be a set with at most $8$ distances whose diameter graph contains a $15$-cycle and whose convex hull has at most $15$ vertices. Then
$|X|\le16$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:diam}, $X_D$ consists of the $15$ points of the cycle, and the diameter graph has no other edges. By Lemma~\ref{lem:c15}, $X_D$ is a regular $15$-gon. Let $q\in X\setminus X_D$. Its
distances to the vertices are smaller than $D$, so they take at most $7$ values. If $q$ is not the centre, each value occurs at most twice, so there are at
least $8$. So $X\setminus X_D$ contains at most the centre.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $X$ be a set of $19$ points with at most $8$ distances. By Lemma~\ref{lem:hull}, $\conv X$ has at most $15$ vertices, so $m\le15$ by Lemma~\ref{lem:diam}(1). If
the diameter graph restricted to $X_D$ is not a single cycle, Corollary~\ref{cor:remove} gives at least $19-7=12$ points of $X$ with at most $7$ distances. If it is a single cycle and
$m\le13$, it gives at least $19-\frac{m+1}2\ge12$ such points. In both cases $X$ is similar to $H_2$ by Proposition~\ref{prop:extend}. If it is a cycle with $m=15$, then $|X|\le16$ by
Lemma~\ref{lem:R15}, a contradiction. This proves (1), and (2) was deduced from (1) in the introduction.\qed

\section{Sets of 18 points}\label{sec:eighteen}

The same steps apply to $18$ points if we start from sets of $11$ points. This section uses one more classification, which Theorem~\ref{thm:main} does not need.

\begin{theorem}[{computer-assisted; \cite{E11} and \cite[Theorem~28]{AC}}]\label{thm:eleven}
Up to similarity there are exactly \href{https://affinemess.com/fixed-distances.html\#n11d7}{$2094$ sets} of $11$ points in the plane with $7$ distances, $64$ with $6$, $4$
with $5$, and none with fewer.
\end{theorem}

\begin{theorem}[computer-assisted]\label{thm:eighteen}
Up to similarity there are exactly $5$ sets of $18$ points in the plane with at most $8$ distances: the $4$ sets obtained from $H_2$ by removing one point, namely the centre, a corner, the
midpoint of a side, or a point next to the centre; and the set $P$ of the lattice points $(a,b)$ with
\[
  -1\le a+b\le3,\qquad |a|\le2,\qquad |b|\le2 ,
\]
which has rows of $4$, $5$, $4$, $3$ and $2$ points (Figure~\ref{fig:P}). All $5$ have the squared distances of $H_2$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.6]
  \foreach \a in {-4,...,4} \foreach \b in {-4,...,4} {
    \pgfmathsetmacro{\x}{0.5*\a-0.5*\b}\pgfmathsetmacro{\y}{0.8660254*(\a+\b)}
    \pgfmathparse{abs(\x)<3.3 && \y<3.6 && \y>-1.9 ? 1 : 0}
    \ifnum\pgfmathresult=1 \fill[gray!45] (\x,\y) circle (1pt);\fi}
  \foreach \a in {-2,...,2} \foreach \b in {-2,...,2} {
    \foreach \da/\db in {1/0,0/1,-1/1} {
      \pgfmathtruncatemacro{\c}{\a+\da}\pgfmathtruncatemacro{\d}{\b+\db}
      \pgfmathparse{(\a+\b<=3 && \a+\b>=-1 && abs(\c)<=2 && abs(\d)<=2 && \c+\d<=3 && \c+\d>=-1) ? 1 : 0}
      \ifnum\pgfmathresult=1
        \draw[line width=0.9pt,black!70] (0.5*\a-0.5*\b, 0.8660254*\a+0.8660254*\b) -- (0.5*\c-0.5*\d, 0.8660254*\c+0.8660254*\d);\fi}}
  \foreach \a in {-2,...,2} \foreach \b in {-2,...,2} {
    \pgfmathparse{(\a+\b<=3 && \a+\b>=-1) ? 1 : 0}
    \ifnum\pgfmathresult=1 \fill (0.5*\a-0.5*\b, 0.8660254*\a+0.8660254*\b) circle (3.2pt);\fi}
\end{tikzpicture}
\caption{The $18$-point set $P$, which is not contained in a set of $19$ points with $8$ distances.}\label{fig:P}
\end{figure}

\begin{proof}
Let $X$ have $18$ points and at most $8$ distances. As in Section~\ref{sec:proof}, $m\le15$ and the diameter graph is not a $15$-cycle, so Corollary~\ref{cor:remove} gives at least
$18-7=11$ points with at most $7$ distances. The program \gfile{eight-distances/extensions/extend.py}{extend.py} extends each of the $2162$ sets of Theorem~\ref{thm:eleven} by $7$ points, as in
Section~\ref{sec:extend}. Here the program checks that enough points of $Y$ at old distances are never collinear. It finds $15970$ completions, which form $5$ similarity classes, the ones listed.

By Theorem~\ref{thm:main}, a set of $19$ points with $8$ distances that contains $P$ would be similar to $H_2$. But $P$ is not similar to $H_2$ minus a point. In $H_2$ minus a point at least two pairs are at the largest distance, and they have the same midpoint. In $P$ the three
pairs at the largest distance have the different midpoints $(0,0)$, $(1,0)$ and $(0,1)$.
\end{proof}

\section{What the proof uses, and checks}\label{sec:uses}

\subsection*{Published results} Theorem~\ref{thm:altman}; Lemmas 3--5 and 9 of \cite{W}, for Lemma~\ref{lem:diam}(3); the small values $g(2)=5$ and the $7$-point sets with $3$
distances \cite{EF}; and from \cite{AC} the certified lists $L_5,L_6,L_7$ (Proposition~4) and the sets with at most $6$ distances (Theorem~28).

\subsection*{Computations for Theorem~\ref{thm:main}}
\begin{enumerate}
\item Theorem~\ref{thm:twelve}, with Lemma~\ref{lem:curves}: the programs in \gdir{seven-distances/twelve}{twelve} and \gdir{seven-distances/thirteen}{thirteen}, with Singular, PARI, FLINT and two SAT solvers. This is by
far the largest computation in the proof.
\item Proposition~\ref{prop:extend}: \gfile{eight-distances/extensions/extend.py}{extend.py}.
\end{enumerate}
The result depends above all on the completeness of the list of Theorem~\ref{thm:twelve}. Astra, an AI agent built on ChatGPT, reviewed the paper and the programs in two reports, and reproduced the search of Proposition~\ref{prop:seven}, the checks on the families, and all runs of
\texttt{extend.py}. The numbers of rigid $7$-point sets agree with a separate computation with the solver msolve. The whole search for Theorem~\ref{thm:twelve} was
repeated with separately written programs and other methods, and gives the same $972$ sets (see below). The paper has not been refereed by a human.

\subsection*{Checks}
\begin{itemize}
\item The programs in \gdir{seven-distances/twelve-check}{twelve-check} find the sets of Theorem~\ref{thm:twelve} again. They generate the patterns of $7$ points with at most $6$ distances themselves, solve them with msolve and Macaulay2,
find the added points as intersections of circles and bisectors in floating point, and treat the families by exhaustive search over $38$ finite fields, without parametrisations. The outcome is the same $4667$ patterns, $8038$ rigid sets and
$972$ sets of $12$ points. The reduction to $7$ points (Proposition~\ref{prop:seven}) and the conditions for its two remaining cases are the same as here, and the search over finite fields is strong evidence but not a proof.
\item \gfile{eight-distances/extensions/check\_numeric.py}{check\_numeric.py} repeats the extensions of the $12$-point and $11$-point sets in floating point. It shares no code with \texttt{extend.py} and
finds the candidates as intersections of two circles. The numbers of candidates, the largest sizes and the numbers of completions agree as multisets, and no comparison of distances was close to its tolerance.
\item The number $866$ can be found without the list and without \texttt{extend.py}, as a lower bound, by a count that Astra proposed. Normalise every $12$-point subset of $H_2$ with at most $7$ distances by the symmetries of the lattice, and count the images of $H_2$ that contain
the same normalised set. All these sets contain two points at distance $1$, so the similarities between them are symmetries of the lattice. There are $836$ normalised sets. Of these, $807$ lie in $1$ image of $H_2$, $28$ in $2$ and $1$ in $3$, and $807+2\cdot28+3=866$. So the completions that the
program finds are exactly those that must exist. The same count in $H_2$ minus a point and in $P$ gives the $15970$ completions of Section~\ref{sec:eighteen}
(\gfile{eight-distances/extensions/count\_check.py}{count\_check.py}).
\item The $12$-point subsets of $H_2$ with at most $7$ distances form $836$ similarity classes. They are exactly the $836$ sets that extend to $19$ points. The
same holds for the $1739$ classes of $11$-point subsets (\gfile{eight-distances/extensions/subsets\_check.py}{subsets\_check.py}). This tests the lists and the extension program against each
other.
\item A second route to Theorem~\ref{thm:main}: by Corollary~\ref{cor:remove}, every $19$-point set with $m\le15$ contains at least $11$ points with at most $7$ distances, also when
the diameter graph is a $15$-cycle. Extending the $2162$ sets of Theorem~\ref{thm:eleven} by $8$ points gives $1838$ completions, all similar to $H_2$. This route does not use Lemma~\ref{lem:c15}. It is not
independent of the first one, because the lists of $11$ and $12$ points were found by the same programs.
\item An independent proof that $g(8)\le19$ is written up in \cite{First}. It uses only the $14$-point sets of \cite{AC}, an exhaustive search over the order relations of the distances among $14$ and $15$ endpoints,
and an interval-arithmetic certificate for $13$ points. It does not use Theorem~\ref{thm:twelve}. Its search for the $15$-cycle also confirms that all $15$ points lie on a circle.
\item A search by distances alone finds the same $5$ sets of $18$ points among all sets with squared distances in $\{1,3,4,7,9,12,13,16\}$
(\gfile{eight-distances/extensions/eighteen.py}{eighteen.py}).
\end{itemize}

\subsection*{Software and data}
The programs and their outputs are in the folders \gdir{eight-distances}{eight-distances} and \gdir{seven-distances}{seven-distances} of the repository \cite{code}.

\subsection*{Authorship}
Alon Amit posed the problem and directed the research. The claim $g(8)=19$ and the architecture of its first proof \cite{First} were put forward by Dot, an AI agent built on ChatGPT, with its own computations, which
were not used. Dot also audited parts of the programs behind Theorems~\ref{thm:twelve} and~\ref{thm:eleven} and proposed the exact treatment of points outside the number field of $K$. Astra, another agent built on ChatGPT, wrote two referee reports. Its second report contains the proofs given here of
Theorem~\ref{thm:main}(2) from~(1), of Lemma~\ref{lem:hull}, of Steps~4--7 of Lemma~\ref{lem:c15}, of the collinearity statement in Proposition~\ref{prop:extend} and of the end of Proposition~\ref{prop:seven}, and it asked for Lemma~\ref{lem:curves} and for the exact comparisons
in \texttt{extend.py}. Claude, an AI model developed by Anthropic, found the overall proof, wrote all software used here, carried out the computations, checked the arguments from the reports, and wrote the manuscript.


\begin{thebibliography}{99}

\bibitem{A} E. Altman, On a problem of P. Erdős, \emph{Amer. Math. Monthly} \textbf{70} (1963), 148--157.

\bibitem{AC} A. Amit and Claude (Anthropic), The largest planar seven-distance sets, Hexagon
\texttt{2610.00534v3} (2026),\newline \url{https://hexagonmath.org/2610.00534v3}.

\bibitem{First} A. Amit and Claude (Anthropic), Planar eight-distance sets have at most nineteen points, first version of this paper (4 December 2026),
\gfile{eight-distances/paper/first-proof.pdf}{first-proof.pdf}.

\bibitem{E11} A. Amit and Claude (Anthropic), Eleven points, seven distances: programs, list and proof (2026), \gdir{seven-distances/eleven}{seven-distances/eleven}.

\bibitem{code} A. Amit and Claude, Planar distance sets: software and data, GitHub repository,\newline \gurl{tree/\reporef}.

\bibitem{EF} P. Erdős and P. Fishburn, Maximum planar sets that determine $k$ distances, \emph{Discrete
Math.} \textbf{160} (1996), 115--125.

\bibitem{F} P. Fishburn, Convex polygons with few intervertex distances, \emph{Comput. Geom.} \textbf{5}
(1995), 65--93.

\bibitem{W} X. Wei, A proof of Erdős--Fishburn's conjecture for $g(6)=13$, \emph{Electron. J. Combin.}
\textbf{19}(4) (2012), \#P38.

\end{thebibliography}
\end{document}